\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={A uniform relative Airy law for survivor counts in three-speed ballistic annihilation},
  pdfauthor={Yiheng Fang}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\Ai}{Ai}
\DeclareMathOperator{\Res}{Res}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\law}{\pi_{n,p}}

\title{A uniform relative Airy law for survivor counts\\
in three-speed ballistic annihilation}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the joint counts of left-moving, stationary and right-moving
survivors among \(n\) particles in one-dimensional ballistic annihilation
with Poisson initial positions. The stationary probability is
\(p=1/4+\lambda n^{-1/3}\), and the two moving velocities are equally
likely. We prove an Airy local limit theorem with relative error
\(O(n^{-1/12})\), uniformly for bounded \(\lambda\) and weighted survivor
counts \(k=\ell+r+2(s+1)\) up to \(C\sqrt n\). At fixed \(k\), the
leading dependence on the stationary count \(s\) is an exponential tilt.
After removal of this tilt, the ratio of the probabilities for the
largest and smallest admissible \(s\) tends to \(\exp(\kappa^2/2)\)
when \(k/\sqrt n\to\kappa>0\). This identifies the sharp scale for a
further composition-dependent correction. We also obtain the joint
limiting density on the \(n^{1/3}\) scale.
\end{abstract}

\noindent\textit{Keywords.} Ballistic annihilation, survivor counts, local limit theorem,
Airy function, moderate deviations.

\smallskip
\noindent\textit{2020 Mathematics Subject Classification.}
Primary 60K35, secondary 60F05, 60F10.

\section{Introduction}

In the symmetric three-speed model of ballistic annihilation with
Poisson initial positions on the full line, almost surely every particle
eventually disappears at the critical stationary fraction \(1/4\)
\cite{HST}. In a finite system, moving particles can escape through
either end and stationary particles can remain behind. How many particles
escape to each side, and how many remain at rest? We study the joint
probabilities of these three counts as the initial stationary fraction
varies through the critical window.

Take the first \(n\) points of a rate-one Poisson process on the positive
half-line, in increasing order. Independently of the points, assign
independent velocities \(-1,0,+1\) with respective probabilities
\(q,p,q\), where \(q=(1-p)/2\). Each particle moves at its assigned
velocity until it collides with another particle, at which time both
disappear. A triple meeting would require two disjoint sums of exponential
gaps to be equal. Almost surely this occurs for none of the finitely
many candidate triples. Write \(L_n,S_n,R_n\) for the numbers of particles
of the three respective velocities that never collide, and set
\[
 \law(\ell,s,r)=\PP_p\{(L_n,S_n,R_n)=(\ell,s,r)\}.
\]
For \(n=0\) all three counts are zero.

Droz, Rey, Frachebourg and Piasecki~\cite{DRFP} analyzed the kinetics of
the symmetric three-velocity model with Poisson initial positions.
Haslegrave, Sidoravicius and Tournier~\cite{HST} proved the phase
transition at \(p=1/4\) for renewal initial positions. Their first-arrival
generating function satisfies a quartic equation
\cite[Theorem~2, equation~(1)]{HST}, from which they obtained
first-arrival asymptotics for fixed \(p\) \cite[Theorem~13]{HST}.
For finite systems, Haslegrave and Tournier~\cite[Theorem~1 and
Corollary~2]{HT} proved universality of the skyline and the joint
survivor counts under uniform permutation of prescribed spacings, with
a symmetric rule for triple collisions. We use a decomposition that
groups the completely annihilated intervals of their skyline
\cite[Section~3]{HT}. The new estimate below tracks
the three counts jointly as both \(p\) and the counts vary with \(n\).
Its relative precision resolves differences between compositions even
where the probabilities are exponentially small.

\subsection{The local law}

For \(n\ge1\) and \(\ell,s,r\) nonnegative integers, put
\begin{equation}\label{eq:parameters}
 m=n^{1/3},\qquad p=\frac14+\frac{\lambda}{m},\qquad
 j=s+1,\qquad d=\ell+r,\qquad k=d+2j.
\end{equation}
We call a triple admissible if \(\ell+s+r\equiv n\pmod 2\) and
\(\ell+s+r\le n\). The size constraint holds automatically in the
range below for all sufficiently large \(n\). Define, for \(x\ge0\),
\begin{equation}\label{eq:airy-profile}
 c=(2/3)^{1/3},\qquad
 A_\lambda(x)=c\exp\left(-\frac{64\lambda^3}{27}-\frac{4\lambda x}{3}\right)
 \Ai\left(c\left(x+\frac{8\lambda^2}{3}\right)\right),
\end{equation}
where \(\Ai\) denotes the Airy function.

\begin{theorem}[Uniform relative local law]\label{thm:local}
Fix \(C>0\) and \(0\le\Lambda<\infty\). As \(n\to\infty\), uniformly
for \(|\lambda|\le\Lambda\) and admissible triples with \(k\le C\sqrt n\),
\begin{equation}\label{eq:main}
 \law(\ell,s,r)=
 \frac{8k}{n^{4/3}}A_\lambda(k/m)
 \exp\left(\frac{8\lambda j}{m}+\frac{jk-k^2/6}{n}\right)
 \left(1+O_{C,\Lambda}(n^{-1/12})\right).
\end{equation}
The probability is zero for the other parity.
\end{theorem}

The shift \(s\mapsto s+1\) counts the intervals separated by the
stationary survivors. It matters even for the empty outcome. For
instance, at \(p=1/4\) and along even \(n\), the probability of complete
annihilation is asymptotic to \(16c\Ai(0)n^{-4/3}\).
At the opposite end of the range, the two terms \(jk/n\) and
\(-k^2/(6n)\) in the exponent can both contribute at order one.
By Proposition~\ref{prop:coeff}, the probability at fixed \(k,j\)
is exactly the same for all splits of \(k-2j\) between \(\ell\) and
\(r\). Thus at fixed \(k\) we can describe the dependence on the
composition entirely in terms of \(j\).

\begin{corollary}[Dependence on the composition]\label{cor:sharp}
Let
\[
 M_n(k,j,\lambda)=\frac{8k}{n^{4/3}}A_\lambda(k/m)e^{8\lambda j/m}.
\]
Uniformly for bounded \(\lambda\), the ratio \(\law(\ell,s,r)/M_n(k,j,\lambda)\)
tends to one on admissible triples with \(k\le h_n\) whenever
\(h_n=o(\sqrt n)\). Along admissible sequences with
\(k/\sqrt n\to\kappa>0\) and \(j/k\to\beta\), this ratio tends to
\(\exp(\kappa^2(\beta-1/6))\).

In particular, at the same \(n,k,\lambda\), let \(j_-\) and \(j_+\)
be the smallest and largest admissible values of \(j\), and let
\(\pi_-,\pi_+\) be the corresponding probabilities with \(r=0\).
If \(k/\sqrt n\to\kappa>0\), then
\begin{equation}\label{eq:ratio}
 \frac{\pi_+ e^{-8\lambda j_+/m}}{\pi_- e^{-8\lambda j_-/m}}
 \longrightarrow e^{\kappa^2/2}.
\end{equation}
Consequently no multiplier of \(M_n\) depending only on \(n,k,\lambda\)
gives a uniform relative asymptotic on \(k\le h_n\) if
\(\limsup_{n\to\infty}h_n/\sqrt n>0\).
\end{corollary}

For fixed \(\lambda\ne0\), the tilt itself first distinguishes the two
extremes at \(k\) of order \(m\). This is also the scale of the joint
weak limit.

\begin{corollary}[Joint scaling limit]\label{cor:weak}
If \(\lambda=\lambda_n\to\lambda_*\in\R\), then
\(m^{-1}(L_n,S_n,R_n)\) converges in distribution to a probability
measure on \([0,\infty)^3\) with Lebesgue density
\begin{equation}\label{eq:density}
 g_{\lambda_*}(u,v,w)
 =4(u+2v+w)e^{8\lambda_*v}A_{\lambda_*}(u+2v+w).
\end{equation}
\end{corollary}

\subsection{Method of proof}

Section~\ref{sec:blocks} derives an exact coefficient formula from
first arrivals. Lagrange inversion in Section~\ref{sec:integral}
puts the critical point at the origin in a logarithmic coordinate.
On the scale \(m^{-1}\) the phase is cubic, with linear coefficient
\(-k/m\). As \(k/m\) increases, a vertical line through the positive
saddle gives a Gaussian bound. We keep the translated line a fixed
distance from the origin when the saddles approach each other.
Section~\ref{sec:localize} shows that the Airy integral on this line
is bounded below by a fixed fraction of the integral of its modulus
and proves a matching bound on the full coefficient contour.
Section~\ref{sec:expansion} evaluates the first two correction terms
and proves Theorem~\ref{thm:local}. Sections~\ref{sec:sharp}
and~\ref{sec:weak} prove the corollaries.

\section{First arrivals and the joint generating function}\label{sec:blocks}

Throughout this section \(0<p<1\) is fixed. An interval consists of
consecutive particles in their initial order. When run in isolation,
it keeps its internal gaps and velocities. We use ordinary generating
functions in which the coefficient of \(z^a\) is the probability of
the specified event for an interval of size \(a\). Events determined by
the internal gaps and velocities of disjoint intervals are independent.
Thus a unique decomposition into intervals of this kind gives a product
of generating functions, with any unused gaps integrated out.

\subsection{Cutting at survivors}

Survivors occur in nondecreasing velocity order, since two surviving
trajectories with inverted velocities would meet. Call a nonempty
interval a \emph{left block} if its last particle moves left and is
its sole survivor in isolation. A \emph{right block} is the reflection
of a left block, with all velocities negated. Its first particle moves
right and is its sole survivor. By symmetry the two types have the same
generating function \(f(z)\). Let \(E(z)\) count completely annihilated
intervals, including the empty one.

\begin{lemma}\label{lem:cut}
The first surviving left mover, in initial order, ends a prefix that is
a left block. Conversely, a prefix that is a left block supplies this
survivor for every extension on the right, and the extension evolves
in isolation. The reflected assertions hold for the last surviving
right mover and a suffix that is a right block.
\end{lemma}

\begin{proof}
No particle initially to the right of a left mover can catch it.
While alive, the left mover separates the two sides, since no trajectory
can cross its path. Thus its survival is determined by its prefix.
If it survives, the suffix evolves independently of the prefix and
any survivor to its left must also move left. Taking the first such
survivor gives the stated cut and its uniqueness. Reflection gives
the assertion for a right mover.
\end{proof}

Consider a stationary target and run the particles on its right in
isolation. Any particle that reaches the target location in this
isolated system escapes to the left forever. Surviving left movers
reach the location in initial order, so the first arrival is supplied
by the left block of Lemma~\ref{lem:cut}. Its time is the distance from
the far end of this block to the target. In the absence of an arrival
we assign time \(+\infty\). Define the arrival from the left by
reflection. In the presence of the target the two sides cannot interact
before the first hit. Hence the earlier finite arrival hits the target,
and the target survives exactly when both times are infinite.

The arriving particle separates its block from the outer part of its
side until the hit. Every other particle of the block must disappear
before the hit, since the space between the arriving particle and the
target shrinks to zero and triple meetings are excluded. In particular,
if the arriving particle starts at the outer endpoint of its side, the
hit exhausts that side. The opposite side then follows its isolated
evolution for all time. This last condition is important. At positions
\((1,3,4,9)\) with velocities \((+1,+1,0,-1)\), the second particle
hits the stationary target at time \(1\). The first particle then meets
the fourth at time \(4\), although the fourth would survive in isolation.

For a right block, a stationary target and a left block in that order,
the generating function is \(pzf^2\). To compare the two arrival times,
include the gaps adjacent to the target, one on each side. Reflection
and velocity reversal exchange the times and preserve total size and
probability. Ties have probability zero. Thus either strict ordering
has generating function \(pzf^2/2\). This symmetry applies after summing
over the two block sizes at a fixed total size.

\subsection{The first-arrival equation}

The prefix characterization identifies \([z^a]f\) with the probability
that particle \(a\) is the first to reach the origin in the half-line
system. We give a finite-interval derivation of the equation of
Haslegrave, Sidoravicius and Tournier~\cite[Theorem~2]{HST}.

\begin{lemma}\label{lem:quartic}
The series \(f\) is the unique formal power series with \(f(0)=0\)
satisfying
\begin{equation}\label{eq:quartic}
 f=z\phi(f),\qquad
 \phi(u)=\tfrac12\bigl(1-p+(1+2p)u^2-pu^4\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let \(h(z)\) count intervals whose first and last particles move right
and left, respectively, and collide with each other. All interior
particles disappear by the meeting. The last particle shields the
interval from any suffix until the collision, so the test for this
pairing is unchanged by adjoining or removing a suffix.

If the first particle moves right and hits a stationary particle at
index \(i\), it gives the first arrival from the left. Being the far
endpoint of the arriving right block, it forces this block to fill
the prefix through \(i-1\). Conversely, for such a prefix, the hit
occurs precisely when its arrival precedes the arrival from the right.
In this case the right interval evolves throughout as in isolation.

We first classify left blocks by the fate of the first particle.
A left mover forces a singleton, of weight \(qz\). A stationary first
particle must be hit by an arriving left block, leaving a further left
block that ends at the last particle. Indeed, the arriving particle
shields the suffix until the hit, after which nothing remains on its
left. This case contributes \(pzf^2\). A right mover paired with a
left mover leaves a left block beyond the pair, contributing \(hf\).
Finally, if the first particle hits a stationary target, the interval
to the right of the target must itself be a left block. Its arrival
must be later than the one from the left, giving \(pzf^2/2\) by
reflection. These conditions are also sufficient in each case. Thus
\begin{equation}\label{eq:f-rec}
 f=qz+\tfrac32 pzf^2+hf.
\end{equation}

We next count all systems beginning with a right mover. If it survives,
every survivor moves right. Repeated suffix cuts leave no remainder
because the first particle survives, giving \(\sum_{a\ge1}f^a=f/(1-f)\).
A collision with a left mover contributes \(h/(1-z)\), allowing an
arbitrary suffix. For a hit on a stationary target, the right interval
either sends no arrival or sends a later arrival. The former intervals
have generating function \((1-f)/(1-z)\) by Lemma~\ref{lem:cut}.
In the latter case the first left block determines the time independently
of the remaining suffix. Comparing the two blocks at the target before
adjoining this suffix yields
\[
 \frac{qz}{1-z}
 =\frac{f}{1-f}+\frac{h}{1-z}
   +\frac{pz}{1-z}\left(f(1-f)+\frac{f^2}{2}\right).
\]
Solving for \(h\) gives
\(h=qz-(1-z)f/(1-f)-pz(f-f^2/2)\).
Substitution in \eqref{eq:f-rec} and multiplication by \(1-f\)
give \eqref{eq:quartic}. The factor \(z\) on the right determines
successive coefficients uniquely.
\end{proof}

\subsection{Counting all three types}

\begin{proposition}\label{prop:coeff}
With \(d=\ell+r\), \(j=s+1\), set
\[
 G(u)=\frac{2pu}{1-p-pu^2},\qquad H(u)=u^dG(u)^j.
\]
For every \(n\ge0\),
\begin{equation}\label{eq:coeff}
 \law(\ell,s,r)=\frac1p[z^{n+1}]H(f(z)).
\end{equation}
In particular the split of \(d\) between left and right movers has
no effect on the probability.
\end{proposition}

\begin{proof}
Cut off \(\ell\) left blocks and \(r\) right blocks using
Lemma~\ref{lem:cut}. The stationary survivors in the middle separate
\(s+1\) completely annihilated intervals. Conversely a completely
annihilated interval cannot send a particle to an exterior stationary
boundary, since that particle would escape in isolation. Thus inserting
the stationary separators suffices. The unique decomposition gives
\[
 \sum_{n\ge0}\law(\ell,s,r)z^n=f^d(pz)^s E^{s+1}.
\]
Summing over the three counts and solving for \(E\) yields
\[
 \frac{1}{1-z}=\frac{E}{(1-f)^2(1-pzE)},\qquad
 E=\frac{(1-f)^2}{1-z+pz(1-f)^2}.
\]
By \eqref{eq:quartic} and the identity
\[
 \phi(u)-u+pu(1-u)^2=\tfrac12(1-u)^2(1-p-pu^2)
\]
we get \(pzE=G(f)\). Multiplying the generating function of the
specified counts by \(pz\) gives \(H(f)\), as required.
\end{proof}

\section{Coefficient inversion and parity}\label{sec:integral}

We now use \eqref{eq:parameters}, with \(C,\Lambda\) fixed as in
Theorem~\ref{thm:local}. We take \(n\) sufficiently large that
\(1/8\le p\le3/8\). Constants in estimates may depend on \(C,\Lambda\).
Put
\[
 N=n+1,\qquad \delta=p-\tfrac14=\lambda/m,\qquad x=k/m,
\]
and define
\begin{equation}\label{eq:BD}
 B(w)=e^w\phi(e^{-w}),\qquad
 D(u)=d+j\frac{1-p+pu^2}{1-p-pu^2}.
\end{equation}
Then \(uH'(u)=D(u)H(u)\). By Lemma~\ref{lem:quartic} and
\(\phi(0)>0\), the relation \(z=u/\phi(u)\) gives a local analytic
inverse to \(u=f(z)\). To evaluate \eqref{eq:coeff}, we differentiate
before changing variables in the residue. This gives
\begin{align*}
 N[z^N]H(f(z))
 &=[z^{N-1}]H'(f(z))f'(z)\\
 &=\Res_{u=0} H'(u)\left(\frac{\phi(u)}{u}\right)^N\dd u .
\end{align*}
The poles of \(G\) have modulus \(\sqrt{(1-p)/p}>1\), so we can
integrate on any circle \(|u|=e^{-a}\), \(a\ge0\). Writing
\(u=e^{-a-\ii\theta}\) and reversing the orientation gives
\[
 \law(\ell,s,r)=\frac{1}{2\pi pN}
 \int_{-\pi}^{\pi} F(a+\ii\theta)\,\dd\theta,\qquad
 F(w)=D(e^{-w})H(e^{-w})B(w)^N .
\]
Since \(\phi\) is even and \(G\) is odd,
\(F(w+\ii\pi)=(-1)^{d+j+N}F(w)\). The sign is positive precisely
when \(\ell+s+r\equiv n\pmod 2\). The opposite parity is also excluded
by pair annihilation. For the allowed parity we therefore have
\begin{equation}\label{eq:contour}
 \law(\ell,s,r)=
 \frac{2}{pN}\frac{1}{2\pi}\int_{-\pi/2}^{\pi/2}
 F(a+\ii\theta)\,\dd\theta.
\end{equation}
The differentiation in the inversion formula will supply the factor
\(k\) through \(D\), even when \(k\) stays bounded.

\section{The Airy integral and contour localization}\label{sec:localize}

With \(w=v/m\), the first terms of \(n\log B(w)-kw\) give the cubic
\[
 P(v)=\tfrac12v^3-2\lambda v^2-xv .
\]
To choose a line of integration, set
\begin{equation}\label{eq:shift}
 \alpha=\frac{4\lambda}{3},\qquad
 X=x+\frac{8\lambda^2}{3},\qquad
 \rho=\sqrt{2X/3},\qquad b=\max\{1,\rho\},\qquad t=\alpha+b.
\end{equation}
Since \(\rho^2=\alpha^2+2x/3\), we have \(t>0\) for \(x>0\).
Translation gives
\begin{align}
 P(\alpha+z)&=\tfrac12 z^3-Xz-\frac{64\lambda^3}{27}
                         -\frac{4\lambda x}{3},\label{eq:translate}\\
 P(t+\ii y)&=P(t)-\tfrac32by^2
    +\ii\left(\tfrac32(b^2-\rho^2)y-\tfrac12 y^3\right).
    \label{eq:cubic}
\end{align}
For \(\rho\ge1\), \(t\) is the larger real saddle. For \(\rho<1\),
the choice \(b=1\) keeps the Gaussian decay uniform.

\begin{lemma}[Size of the Airy integral]\label{lem:airy}
For every \(x\ge0\) and \(\lambda\in\R\),
\begin{equation}\label{eq:airy-bound}
 \frac{1}{2\pi}\int_{\R}e^{P(t+\ii y)}\,\dd y=A_\lambda(x),
 \qquad
 \frac59\le\sqrt{6\pi b}\,e^{-P(t)}A_\lambda(x)\le1 .
\end{equation}
\end{lemma}

\begin{proof}
Use the vertical contour representation
\[
 \Ai(h)=\frac{1}{2\pi\ii}
 \int_{\sigma-\ii\infty}^{\sigma+\ii\infty}
          \exp(z^3/3-hz)\,\dd z,\qquad \sigma>0,\quad h\in\R .
\]
One may take this as the definition. Gaussian decay on vertical lines,
uniform for \(\sigma\) in compact subintervals of \((0,\infty)\),
gives independence of the line by integration on rectangles.
Substituting \(v=\alpha+cz\) in the cubic integral and using
\eqref{eq:translate} proves the equality.

For the bounds let \(Z\) be a centered Gaussian with variance \(1/3\).
After the change of variables \(u=\sqrt b\,y\), the imaginary part
integrates to zero by oddness. Equation~\eqref{eq:cubic} gives
\[
 \sqrt{6\pi b}\,e^{-P(t)}A_\lambda(x)
 =\EE\cos\left(\gamma Z-\frac{Z^3}{2b^{3/2}}\right),
 \qquad
 \gamma=\frac{3(b^2-\rho^2)}{2\sqrt b}.
\]
Here \(0\le\gamma\le3/2\), since either \(b=\rho\) or \(b=1\).
The mixed term in the squared phase is nonpositive. Using
\(\EE Z^6=5/9\), we find
\[
 \EE\left(\gamma Z-\frac{Z^3}{2b^{3/2}}\right)^2
 \le \frac{\gamma^2}{3}+\frac{5}{36b^3}
 \le \frac89.
\]
The bounds follow from \(1-h^2/2\le\cos h\le1\).
\end{proof}

We choose \(a=t/m\) in \eqref{eq:contour}. Throughout the range of
Theorem~\ref{thm:local} we have
\begin{equation}\label{eq:range}
 x\le C m^{1/2},\qquad 1\le b=O(m^{1/4}),\qquad
 0<t\le2b,\qquad a=O(m^{-3/4}).
\end{equation}
The negative coefficient in \(\phi\) makes a bound on the entire circle
necessary. The same shift that gives \eqref{eq:cubic} also controls
the modulus away from the real axis.

\begin{lemma}[Localization]\label{lem:circle}
There are \(K,\eta>0\) such that, uniformly for \(|\theta|\le\pi/2\),
\begin{equation}\label{eq:loc}
 |F(a+\ii\theta)|
 \le K k H(e^{-a})B(a)^N \exp(-\eta b m^2\theta^2).
\end{equation}
\end{lemma}

\begin{proof}
Write \(U=q e^a\), \(V=(1+2p)e^{-a}/2\), \(W=p e^{-3a}/2\).
Then
\(B(a+\ii\theta)=Ue^{\ii\theta}+Ve^{-\ii\theta}-We^{-3\ii\theta}\).
Expanding the squared modulus gives
\begin{align*}
 B(a)^2-|B(a+\ii\theta)|^2
 &=4\sin^2\theta\bigl(J(a,p)+4UW\sin^2\theta\bigr),\\
 J(a,p)&=V(U-W)-4UW .
\end{align*}
Direct evaluation yields \(J(0,p)=1/4-p\) and
\(\partial_a J(0,1/4)=3/4\). Since \(3\alpha/4=\lambda\),
\[
 J(a,p)=-\delta+\frac{3a}{4}+O(a^2+|\delta|a)
       =\frac{3b}{4m}+O(b^2/m^2)\ge\frac{b}{2m}
\]
for all sufficiently large \(m\), by \eqref{eq:range}.
Also \(B(a)\to1\) uniformly. Dividing by \(B(a)^2\), using
\(1-h\le e^{-h}\) and \(|\sin\theta|\ge 2|\theta|/\pi\), and raising
to the power \(N/2\) give the exponential bound in \eqref{eq:loc}
because \(N\ge m^3\).
For \(|u|\le1\) the denominator of \(G\) has modulus at least
\(1-2p\ge1/4\), so \(|D(u)|=O(k)\).
The Taylor coefficients of \(H\) are nonnegative, whence
\(|H(e^{-a-\ii\theta})|\le H(e^{-a})\). Combining these bounds proves
the lemma.
\end{proof}

\section{Uniform expansion on the shifted contour}\label{sec:expansion}

Write \(y=m\theta\), \(v=t+\ii y\), \(w=v/m\), and put
\begin{equation}\label{eq:T}
 T=\frac{8\lambda j}{m}+\frac{jk-k^2/6}{n}.
\end{equation}
The correction to the cubic phase comes from the fourth power of
\(w\) in \(\log B\) and the second power of \(w\) in \(\log G(e^{-w})\).
We first show that their combined contribution can be held constant
over the part of the contour that matters.

\begin{lemma}\label{lem:expand}
For \(|y|\le\log m\), with \(Y=1+|y|\), we have uniformly
\begin{align}
 N\log B(w)-dw+j\log G(e^{-w})
   &=P(v)+T+O(m^{-1/4}Y^5),\label{eq:phase}\\
 D(e^{-w})/k&=1+O(m^{-3/4}Y).\label{eq:amplitude}
\end{align}
The logarithms are the local analytic branches real on the real axis.
\end{lemma}

\begin{proof}
At \((w,p)=(0,1/4)\) both arguments of the logarithms equal one,
and the denominator of \(G(e^{-w})\) is nonzero. On a fixed
neighborhood of this point the logarithms are analytic with uniform
Taylor remainders on a smaller neighborhood. By \eqref{eq:range},
\(w\to0\) uniformly on the stated interval. We use
\begin{align}
 \log B(w)
 &=-2\delta w^2+\tfrac12 w^3-\tfrac38 w^4
     +O(|\delta|\,|w|^3+|w|^5),\label{eq:Bexpand}\\
 \log G(e^{-w})
 &=8\delta-2w+\tfrac32 w^2
     +O(\delta^2+|\delta|\,|w|+|w|^3).\label{eq:Gexpand}
\end{align}
Indeed \(B(0)=1\), \(B'(0)=0\), and the coefficients of \(w^2,w^3,w^4\)
in \(B(w)\) are \((1-4p)/2,2p,(1-40p)/24\), respectively. Taking the
logarithm subtracts half the square of the quadratic coefficient in
degree four. For \(\log G(e^{-w})\) the constant, linear and quadratic
coefficients are
\[
 \log\frac{1+4\delta}{1-4\delta},\qquad
 -\frac{1}{1-2p},\qquad
 \frac{2p(1-p)}{(1-2p)^2}.
\]
Also \(D(e^{-w})=d+j(2+O(|\delta|+|w|))\), which proves
\eqref{eq:amplitude} since \(2j\le k\).

We have \(|v|=O(m^{1/4}Y)\), \(|w|=O(m^{-3/4}Y)\),
\(j\le C m^{3/2}/2\), and \(|\delta|\le\Lambda/m\). Multiplying the
remainders of \eqref{eq:Bexpand} and \eqref{eq:Gexpand} by \(n\) and
\(j\), respectively, gives bounds
\[
 O(m^{-1/4}Y^3+m^{-3/4}Y^5),\qquad
 O(m^{-1/2}+m^{-1/4}Y+m^{-3/4}Y^3).
\]
The extra copy of \(\log B(w)\) from \(N-n=1\) is \(O(|w|^2)\).
Combining the retained terms with \(-dw\) gives
\begin{equation}\label{eq:retained}
 P(v)+\frac{8\lambda j}{m}
       -\frac{3v^4}{8m}+\frac{3jv^2}{2m^2}.
\end{equation}

Set \(v_0=\sqrt{2x/3}\). Since \(0\le\rho-v_0\le|\alpha|\) and
\(0\le b-\rho\le1\), we have \(|v-v_0|=O(Y)\). Factoring differences
of powers gives
\[
 \frac{|v^4-v_0^4|}{m}=O(m^{-1/4}Y^4),\qquad
 \frac{j|v^2-v_0^2|}{m^2}=O(m^{-1/4}Y^2).
\]
At \(v_0\) the last two terms of \eqref{eq:retained} simplify to
\[
 -\frac{3v_0^4}{8m}+\frac{3jv_0^2}{2m^2}
 =-\frac{k^2}{6n}+\frac{jk}{n}.
\]
This proves \eqref{eq:phase}. The estimates use only an upper bound
on \(x\), so they include bounded \(k\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
The phase error in Lemma~\ref{lem:expand} tends uniformly to zero on
\(|y|\le\log m\). Exponentiating and applying \eqref{eq:amplitude}
give
\[
 F((t+\ii y)/m)=
 k e^{P(t+\ii y)+T}\bigl(1+O(m^{-1/4}(1+|y|)^5)\bigr).
\]
By \eqref{eq:cubic}, the absolute error integrated with respect to
\(y\) is \(O(k e^{P(t)+T}m^{-1/4}/\sqrt b)\). In fact, \(b\ge1\)
gives
\[
 \int_{\R}(1+|y|)^5e^{-3by^2/2}\,\dd y
 \le b^{-1/2}\int_{\R}(1+|u|)^5 e^{-3u^2/2}\,\dd u .
\]
This integration preserves the power of \(m\) in the error.

At \(y=0\), \eqref{eq:phase} gives
\(H(e^{-a})B(a)^N\le 2e^{P(t)+T}\) for large \(m\).
Using Lemma~\ref{lem:circle} on the rest of the contour, we obtain
for some \(\eta'>0\)
\[
 \int_{\log m<|y|\le\pi m/2}|F((t+\ii y)/m)|\,\dd y
 =O\left(\frac{k e^{P(t)+T}}{\sqrt b}
            e^{-\eta'(\log m)^2}\right).
\]
Indeed, one may bound half the Gaussian exponent by its value at the
cutoff and integrate the other half. The same estimate, with \(\eta'\)
decreased if necessary, follows from \eqref{eq:cubic} for the tails
of \(k e^{P(t+\ii y)+T}\) on \(|y|>\log m\).

By \eqref{eq:airy-bound}, \(e^{P(t)}/\sqrt b\) is bounded by an
absolute constant times \(A_\lambda(x)\). Thus the integrated errors
are \(O(m^{-1/4})\) relative to the cubic integral, uniformly even
when \(x\to\infty\). Inserting \(\dd\theta=\dd y/m\) in
\eqref{eq:contour} gives
\[
 \law(\ell,s,r)=\frac{2k}{pNm}e^T A_\lambda(x)
                         \bigl(1+O(m^{-1/4})\bigr).
\]
Finally \(2/(pNm)=8n^{-4/3}(1+O(m^{-1}))\) and
\(m^{-1/4}=n^{-1/12}\), proving \eqref{eq:main}.
\end{proof}

\section{The two scales of composition dependence}\label{sec:sharp}

\begin{proof}[Proof of Corollary~\ref{cor:sharp}]
By Theorem~\ref{thm:local}, the logarithm of the ratio to \(M_n\)
is
\[
 \log\frac{\law(\ell,s,r)}{M_n(k,j,\lambda)}
 =\frac{k^2}{n}\left(\frac{j}{k}-\frac16\right)
   +O_{C,\Lambda}(n^{-1/12}).
\]
Since \(1\le j\le k/2\), this proves the uniform assertion below
\(\sqrt n\) and the limit at \(k/\sqrt n\to\kappa>0\), taking
\(C>\kappa\) in the latter case.

For fixed \(k\) realize each composition by
\[
 (\ell,s,r)=(k-2j,j-1,0).
\]
The total survivor count is \(k-j-1\). Thus for \(k=O(\sqrt n)\)
and large \(n\) the choices of \(j\) are exactly
\[
 1\le j\le\lfloor k/2\rfloor,\qquad j\equiv k-1-n\pmod 2 .
\]
When \(k/\sqrt n\to\kappa>0\), the smallest choice \(j_-\) is \(1\)
or \(2\), and \(j_+\) is within one of \(\lfloor k/2\rfloor\).
The respective limits of the ratio to \(M_n\) are
\(e^{-\kappa^2/6}\) and \(e^{\kappa^2/3}\). More explicitly,
\[
 \frac{\pi_+e^{-8\lambda j_+/m}}{\pi_-e^{-8\lambda j_-/m}}
 =\exp\left(\frac{k(j_+-j_-)}{n}\right)
      \left(1+O_{C,\Lambda}(n^{-1/12})\right),
\]
which proves \eqref{eq:ratio}.

Suppose \(H_*=\limsup h_n/\sqrt n>0\). Choose
\(0<\kappa<\min\{C,H_*\}\) and take \(k=\lfloor\kappa\sqrt n\rfloor\).
Along an infinite subsequence, \(k\le h_n\) and both compositions
above are available. Any common multiplier of \(M_n\) depending only
on \(n,k,\lambda\) would force the ratio in \eqref{eq:ratio} to tend
to one. This contradicts \eqref{eq:ratio} even at \(\lambda=0\).
\end{proof}

For comparison, the leading tilt \(e^{8\lambda j/m}\) tends uniformly
to one for bounded \(\lambda\) on every range \(k\le h_n=o(m)\).
For fixed \(a>0\) and \(k=\lfloor am\rfloor\), the same two choices
satisfy \(j_-/m\to0\) and \(j_+/m\to a/2\). The quadratic correction
vanishes and Theorem~\ref{thm:local} gives
\[
 \frac{\pi_+}{\pi_-}\longrightarrow e^{4\lambda a}
\]
for fixed \(\lambda\). Thus when \(\lambda\ne0\), the two extreme
probabilities already differ by a nontrivial factor on the \(n^{1/3}\)
scale.

\section{The joint limit of the survivor counts}\label{sec:weak}

To pass from local probabilities to a probability density, we control
the mass outside compact sets on the \(m\) scale. For each \(n\), we
use the same \(p=1/4+\lambda/m\) in auxiliary systems of every size
\(i\ge0\). In particular the generating functions in this section
have fixed \(p\) as \(i\) varies.

\begin{lemma}\label{lem:moments}
Uniformly for \(|\lambda|\le\Lambda\),
\[
 \EE_p(L_n+S_n+R_n)=O_\Lambda(n^{1/3}).
\]
\end{lemma}

\begin{proof}
Let \(u_i=\PP_p(L_i=0)\). By Lemma~\ref{lem:cut},
\(u_i=1-\sum_{a=1}^i[z^a]f(z)\), so \(u_i\) is nonincreasing and
the coefficients of \(f\) sum to at most one. The event \(L_i\ge a\)
is specified by \(a\) successive left blocks followed by an arbitrary
suffix. Consequently, for \(0<z<1\),
\begin{equation}\label{eq:moment-series}
 \sum_{i\ge0}u_i z^i=\frac{1-f(z)}{1-z},\qquad
 \sum_{i\ge0}\EE_p L_i\,z^i=\frac{f(z)}{(1-z)(1-f(z))}.
\end{equation}
Here \(0\le f(z)\le z<1\), and \(\EE_p L_i\) is nondecreasing in
\(i\) because appending particles preserves all surviving left movers.

For \(1\le h\le n\), put \(z_h=e^{-1/h}\), \(F_h=f(z_h)\) and
\(\Delta_h=1-F_h\). We claim that
\begin{equation}\label{eq:Delta}
 \Delta_h\asymp_\Lambda h^{-1/3}.
\end{equation}
Indeed \(F_h\ge qz_h\) is uniformly bounded away from zero.
Equation~\eqref{eq:quartic} gives the factorization
\begin{align*}
 2F_h(e^{1/h}-1)
 &=2(\phi(F_h)-F_h)\\
 &=\Delta_h^2\bigl[1-p(1+F_h)^2\bigr]\\
 &=\Delta_h^2\bigl[p\Delta_h(4-\Delta_h)-4\delta\bigr].
\end{align*}
The left side is comparable to \(1/h\), and
\(|\delta|\le\Lambda h^{-1/3}\). Multiplying by \(h\) and writing
\(y=h^{1/3}\Delta_h\), we obtain, for positive constants \(c_1,c_2\),
\[
 c_1\le y^2(4py+4\Lambda),\qquad
 y^2(3py-4\Lambda)\le c_2 .
\]
Since \(1/8\le p\le3/8\), these inequalities bound \(y\) away from
zero and infinity, proving \eqref{eq:Delta}.

By monotonicity, the first series in \eqref{eq:moment-series} at
\(z_h\) is at least \(u_h(1-z_h^{h+1})/(1-z_h)\). Hence
\(u_i=O_\Lambda((i+1)^{-1/3})\) for \(0\le i\le n\), including
\(u_0=1\). The second series at \(z_n\) is at least
\((\EE_p L_n)z_n^n/(1-z_n)\). It follows from \eqref{eq:Delta}
that \(\EE_p L_n=O_\Lambda(m)\), and reflection gives the same bound
for \(\EE_p R_n\).

A stationary particle survives precisely when neither side sends
an arrival. Independence of the two sides and reflection give
\[
 \EE_p S_n=p\sum_{i=0}^{n-1}u_i u_{n-1-i}.
\]
By symmetry it suffices to bound twice the sum over \(i\le(n-1)/2\).
This is \(O_\Lambda(n^{-1/3}\sum_{a=1}^n a^{-1/3})=O_\Lambda(m)\),
as desired.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:weak}]
Lemma~\ref{lem:moments} and Markov's inequality give tightness of the
scaled vectors. Let \(\psi\) be a continuous compactly supported
function on the nonnegative octant. At sites
\((u,v,w)=(\ell,s,r)/m\) in its support, we have
\[
 k/m=u+2v+w+2/m,\qquad j/m=v+1/m.
\]
Thus \(k=O(m)\) and the quadratic correction tends uniformly to zero.
Since \(\lambda_n\to\lambda_*\), Theorem~\ref{thm:local} and continuity
of the profile imply, uniformly on the admissible sites in the support,
\[
 m^3\law(\ell,s,r)=2g_{\lambda_*}(u,v,w)+o(1).
\]
For each \(s,r\), exactly one of the two consecutive values
\(\ell=2a,2a+1\) has the required parity. Pairing these values and
using uniform continuity of \(\psi g_{\lambda_*}\) shows that the
sum over the allowed lattice sites converges to half the unrestricted
Riemann integral with the same integrand. Therefore
\[
 \lim_{n\to\infty}
 \EE_p\bigl[\psi(L_n/m,S_n/m,R_n/m)\bigr]
 =\int_{[0,\infty)^3}\psi(u,v,w)g_{\lambda_*}(u,v,w)
        \,\dd u\,\dd v\,\dd w .
\]

For \(M>0\), take \(\psi\) equal to one on \([0,M]^3\), decreasing
linearly in the maximum coordinate from \(M\) to \(2M\), and zero
beyond \(2M\). The last integral then lies between \(1-O_\Lambda(1/M)\)
and one by Lemma~\ref{lem:moments}. These cutoffs increase to one
as \(M\to\infty\). Monotone convergence gives total mass one, and
multiplying a bounded continuous test function by the same cutoffs
extends the convergence to all such functions.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}